\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks,pdfauthor={Robert Barritz},pdftitle={A sharp triple-logarithmic window for one-sided pole detection}]{hyperref}
\input{glyphtounicode}\pdfgentounicode=1
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\ee}{\mathrm e}\newcommand{\ii}{\mathrm i}
\PaperTitle{A sharp triple-logarithmic window for one-sided pole detection}
\PaperAuthors{Robert Barritz}\PaperPublicVersion{1}\PaperEditionDate{3 December 2026}
\begin{document}\PaperTitleBlock
\begin{abstract}
For absolutely summable exponential expansions with a controlled remainder and pole count
\(N(T)\ll T/\sqrt{\log T\,\log\log T}\), the sharp series-dependent window for one-sided detection has length of order \(\sqrt{\log\log\log U}\) at origin \(U\).
The upper bound holds at every sufficiently late start. For every fixed multiple of this length and every prescribed sequence of starts, one expansion is negative on a subsequence of the closed windows. For counts \(N(T)\ll T/(\sqrt{\log T}(\log\log T)^b)\) with \(b>1/2\), each expansion admits a fixed detection length.
\end{abstract}
\PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} Both theorems, including both directions of each classification, passed a clean source rebuild and a check against this edition. The results are presented as provisional candidate theorems. Claude and GPT reviewed the written proofs. No qualified human mathematical reading is documented.}

\section{The triple-logarithmic window}
Fix \(0<B<2\) and \(\theta<B\). We consider real functions locally integrable on \([0,\infty)\) with an expansion
\[
 g(u)=\sum_{\rho}a_\rho\ee^{\rho u}+O(\ee^{\theta u}),\qquad \sum_\rho|a_\rho|<\infty.
\]
The distinct exponents and nonzero coefficients respect conjugation, real exponents have positive coefficients, and there are finitely many exponents in each bounded height range. Assume \(0\le\Re\rho\le B=\sup\Re\rho\). We retain \(B<2\) and nonnegative real parts to match the predecessor's class. The exponents above \(\theta\) are actual simple poles of the Laplace transform. Local finiteness and absolute summability give normal convergence of the partial fractions off the spectrum. Local integrability at zero and the eventual remainder bound make the remainder transform holomorphic on \(\Re s>\theta\). Count upper exponents, including the real ones, by \(N(T)=\#\{\rho:0\le\Im\rho\le T\}\). Write \(\mathcal C_b\) for this class with the additional bound, at large \(T\),
\[
 N(T)\ll_g T/[\sqrt{\log T}\,(\log\log T)^b].
\]
All logarithms are natural unless a base is indicated. Write \(q(U)=\sqrt{\log\log\log U}\) for sufficiently large \(U\) and
\(I_\theta(U,W)=\int_U^{U+W}\ee^{-\theta u}\max(g(u),0)\,du\).
Say that a positive finite width \(H\) detects a class if for each \(g\) in it some \(d>0\) satisfies \(I_\theta(U,H(U))\ge\ee^{dU}\) for all sufficiently large real \(U\).
\begin{theorem}\label{endpoint}
For each \(g\in\mathcal C_{1/2}\), some \(C,d>0\) give
\(I_\theta(U,Cq(U))\ge\ee^{dU}\) eventually. A prescribed width \(H\) detects
\(\mathcal C_{1/2}\) if and only if \(H(U)/q(U)\to\infty\).
\end{theorem}
\begin{theorem}\label{fixed}
Fix \(b>1/2\). For each \(g\in\mathcal C_b\), some \(C,d>0\) give
\(I_\theta(U,C)\ge\ee^{dU}\) eventually. A prescribed width detects this class if and only if \(H(U)\to\infty\).
\end{theorem}
The constants and onsets may depend on the expansion and the fixed threshold.
The widths need no monotonicity or regularity. The results are asymptotic and give no practical onset.
The endpoint comes from the sum of squared octave occupancies:
if \(n_j\) nodes occupy \([2^j,2^{j+1})\), then
\(\sum_{j\le J}(n_j/2^j)^2\ll\sum_{2\le j\le J}1/(j\log j)\).
Its square root pays for the large frequencies. Removing the entire low range one frequency at a time would exceed that budget. A second filter at a much smaller cutoff makes the low range affordable. Above the endpoint, a different use of the filter gives summable support lengths.
The predecessor \cite[Thms.~1--2]{nine} treats the count \(T/\sqrt{\log T}\) and gives the larger window \(\sqrt{\log\log U}\). The positive averaging theorem in \cite{avg} assumes summability of reciprocal upper ordinates, which these counts need not imply.

Eremenko and Novikov \cite[Thm.~1]{en} bound the lower density of sign changes for suitable real functions with a Fourier spectral gap. Kozma and Oravecz \cite[Thm.~1]{ko} bound zero-free intervals for trigonometric polynomials with finite symmetric integer spectra by a sum of reciprocal frequencies. Here the spectrum can be infinite and the exponents can have unequal real parts. We seek an exponentially large weighted positive part on every sufficiently late forward window, with the window scale determined by the global pole count.

\section{Negative closed windows in a single expansion}
Fix \(D>0\) and an arbitrary sequence tending to infinity. At a proposed start \(U\) set
\[
 J=\lfloor\tfrac12\log_2 U\rfloor,\quad s=\lceil\exp(\sqrt{\log J})\rceil,\quad
 A=2(1+D),\quad h=A\sqrt{\log\log J},\quad \kappa=128A .
\]
For \(s\le j\le J\), place \(m_j=\lceil \kappa 2^j/\sqrt{j\log j}\rceil\) equally spaced nodes in \([X,X+w_j]\), where \(X=2^j,\ w_j=m_j/(64h)\). These bands are disjoint eventually since \(w_j/X=o(1)\) uniformly. Their total number of nodes \(Z\) is \(O_{\kappa}(2^J)=o(U)\). The moving lower cutoff leaves
\[
 \sum_{s\le j\le J}\frac1{j\log j}\ge\log\log(J+1)-\log\log s
 =(\tfrac12+o(1))\log\log J .
\]
For any probability on \([0,h]\), let \(F(z)=\int\ee^{\ii zt}\,d\mu(t)\). Its logarithmic loss against \(dx/[\pi(1+x^2)]\) is at most \(h\), by the disk submean inequality at the half-plane point \(\ii\), Fatou's lemma and \(F(\ii)\ge\ee^{-h}\) \cite[\S2]{nine}. If all node moduli were at most \(\ee^{-10Z}\), interpolation in a band of \(m=m_j\) nodes would give
\[
 |F(x)|\le(2e)^{m-1}\ee^{-10Z}+2(hw_j)^m/m!\le\ee^{-m}.
\]
Here the first bound on the Lagrange basis follows from the equally spaced denominators, and the real and imaginary remainders use \(|F^{(m)}|\le h^m\). Summing the band losses gives at least \(\kappa^2\sum_{s\le j\le J}1/(j\log j)/(1024h)>2h\) eventually, a contradiction. We used \(\pi(1+x^2)\le16X^2\) on each band.
Every convex average of the vectors \((\cos\gamma t,\sin\gamma t)_\gamma\) for \(0\le t\le h\) therefore has norm at least \(\ee^{-10Z}\). Projection onto their compact convex hull gives a unit separating vector. Dividing its trigonometric polynomial by \(\sqrt{2Z}\) gives coefficient mass at most one and \(P(t)\ge\ee^{-12Z}\) on the whole interval.

Choose \(\max(0,\theta)<\beta_0<\beta_1<\cdots\uparrow B\). Set \(E_0=0\). At stage \(n\) fix \(d_n=2^{-n}\exp[-B(E_{n-1}+1)]\) before choosing \(U_n>E_{n-1}\) from the sequence. Require disjoint successive octave ranges, \(h_n\ge Dq(U_n)\), and
\[
 d_n\exp[(\beta_n-\beta_{n-1})U_n-12Z_n]\ge3.
\]
These requirements are eventual since \(s\to\infty,\ h/q(U)\to A\), and \(Z=o(U)\). Put \(E_n=U_n+h_n\) and take
\(g(u)=-\sum_n d_n\ee^{\beta_nu}P_n(u-U_n)\).
This is an absolutely summable coefficient expansion with zero remainder. On \([U_n,E_n]\) the current term is at most \(-3\ee^{\beta_{n-1}u}\), all earlier terms have total modulus at most \(\ee^{\beta_{n-1}u}\), and later terms cost at most \(\sum_{k>n}2^{-k}\). Thus, throughout the closed window,
\[
 g(u)\le -2\ee^{\beta_{n-1}u}+\sum_{k>n}2^{-k}<0
 \qquad (U_n\le u\le E_n).
\] Each block retains a nonzero coefficient. All occupied octaves across all stages are disjoint. For \(k=\lfloor\log_2 T\rfloor\), even charging the last octave in full costs \(O_{\kappa}(2^k/\sqrt{k\log k})\): split the geometric sum at \(k/2\). Dropping zero coefficients only decreases the count. This verifies the count and the unattained supremum on the very expansion giving the negative windows.

\section{The high-frequency filter at shorter length}
Use the bilateral transform \(\widehat\mu(s)=\int\ee^{sv}\,d\mu(v)\).
For \(T\) large put \(J=\lceil\log_2(2+T)\rceil\), \(X_0=2^{\lceil10\log_2 J\rceil}\) and \(L=\sqrt{\log\log J}\). Span is the length of a supporting interval.
\begin{lemma}\label{high}
Fix \(K,C_0>0\). There exists \(J_0(K,C_0)\) such that the following holds whenever \(J\ge J_0\). Consider a conjugate-symmetric finite list in \(|\Re s|\le K,\ X_0\le|\Im s|\le T\).
Suppose each upper dyadic octave \(X=2^j\) contains at most \(C_0 X/\sqrt{j\log j}\) targets with multiplicity. Uniformly over the list, a probability of span \(O_{K,C_0}(L)\) annihilates the targets, with multiplicities.
\end{lemma}
\begin{proof}
We specify how the estimates in \cite[\S\S4--5]{nine} change under the new \(L\). Split octaves by parity and construct a filter for each nonempty color. Use the uniform factor \(U_v(s)=\sinh(vs)/(vs)\), continued at zero. Its instance \(U_L\) supplies grid spacing \(h_0=\pi/L\). For \(n=n_X\) upper targets set
\[
 a_X=\max(1+K,A_0 n/L),\quad E_X=J^4+n a_X/X,\quad \lambda_X=X+|b'|,
\]
where \(b'\) is any real tilt. Fix the absolute constant \(A_0\ge6\) of the continuous redistribution before increasing \(J\). Write \(r_X=X/8\). For each target, truncate the centered Cauchy density of scale \(a_X\) at \(r_X\) and spread the removed mass uniformly over \(r_X/2\le |v|\le r_X\) before translating to its ordinate. This preserves unit mass. Writing \(j_0=\log_2 X_0\), we have uniformly
\[
 \frac{a_X}{X/8}\le\frac{8(1+K)}{X_0}
 +\frac{8A_0C_0}{L\sqrt{j_0\log j_0}}\le1
\]
for sufficiently large \(J\). The resulting density \(p\) satisfies
\[
 n\|p\|_\infty\le
 \frac{1+2(a_X/r_X)^2}{A_0h_0}\le \frac1{2h_0}.
\]
The Cauchy density is bounded by \(1/(\pi a_X)\), its removed mass by \(2a_X/(\pi r_X)\), and the two redistribution intervals have total length \(r_X\). Thus subtracting the \(n\) smoothed targets leaves density between \(1/(2h_0)\) and \(1/h_0\). Round the residual to unit quantiles on the half-grid interval around the band as in \cite[\S4.2]{nine}. The \(O(h_0)\) enlargement fits within the same disjoint intervals for one color.

For clarity, let \(R_X\) be the monic rational factor replacing the old grid zeros with the targets and rounded residual zeros, including their conjugates. The clipped logarithmic kernel has variation \(O(1+\log(2+XL))=O(J)\), and the rounding discrepancy is bounded by one. The continuous potential comparison costs \(O(n a_X/X)\). Hence \(\log|R_X(s)|\le cE_X+\log_+(h_0/D_X(s))\), with \(D_X\) the distance to the removed grid zeros of this octave. On \(|s-b'|\le\eta\lambda_X\) there is a log branch real at \(b'\) with
\[
 |\log R_X(b')|\le cE_X,\qquad |(\log R_X)''(s)|\le cE_X/\lambda_X^2.
\]
Indeed the segment distances in the local Taylor comparison are \(\gg X+|b'|\), the symmetric removal has second moment \(O(a_X X)\), and quantile discrepancy gives \(O(X/\lambda_X^{k+1})\) for derivative order \(k=0,2\). In the proof of \cite[Lemma~3]{nine}, clipping a density of size \(O(1/h_0)\) costs \(O(h_0^{-1}\int_0^{h_0}\log(h_0/v)\,dv)=O(1)\). The grid spacing leaves at most one grid zero within \(h_0/3\). The distance comparison still holds for \(h_0\le\pi\) and sufficiently large \(X_0\), while the variation above fits in \(J^4\). None of these estimates requires separated targets.

Include \(X_0\) once as a dummy scale if absent, with \(R_{X_0}=1,\ E_{X_0}=J^4\) in that case. Set \(m_X=\lceil M E_X\rceil\),
\(F_0=U_L\prod_X U_{1/X}^{m_X}\), and \(F=F_0\prod_X R_X\).
The poles are canceled by distinct zeros of \(U_L\). The inverse density is real, continuous and supported on \([-S,S]\), \(S=L+\sum_Xm_X/X\), by the entire-transform support argument of \cite[\S5]{nine}. The rational factor is bounded outside a list-dependent disk, which suffices for support. The uniform span estimate follows from
\[
 \sum_Xm_X/X\ll_M (1+J^4)/X_0+
 (1+K)\sum_X n_X/X^2+L^{-1}\sum_X(n_X/X)^2=O_{K,C_0,M}(L).
\]
The last sum before its multiplier is \(O(\log\log J)\), and the middle sum is geometrically bounded.

\paragraph{Which estimates carry over.}
Here is the part of \cite[\S\S4--5]{nine} used in the inversion. The continuous redistribution costs \(O(na_X/X)\). Unit-quantile rounding adds a bounded discrepancy against the clipped kernel. The resulting global and local bounds are displayed above. A smoothing factor at scale \(X\), normalized at the tilt \(b'\), contracts in modulus by at least a factor \(\exp[-c\min(1,t^2/\lambda_X^2)]\) in the sense that this expression is an upper bound. The powers \(m_X\) therefore absorb the bounded block losses. The baseline uniform cancels the nearest grid singularity, and the four reserved dummy-scale factors provide an integrable tail, yielding the far integral \(O(\lambda_0\exp(-c_\eta m_{X_0}))\). The baseline mean bound comes from tilted log-concavity and variance. The block bounds in \cite[Lem.~3]{nine} use the clipped logarithm and a disk of radius proportional to \(X+|b'|\). The new occupancy bound enters the support sum above through \(L^{-1}\sum_X(n_X/X)^2\). Inversion uses the local and global block bounds and smoothing estimates from \cite[\S5.1]{nine}. The support argument may use constants for a fixed finite list. The inversion error and the lower bound at the tilted mean are uniform over lists.

\paragraph{Positivity for every tilt.}
Normalize \(F_0,F\) by their positive values at \(b'\), and evaluate at \(b'+it\), writing \(\Phi,\Psi\) for the resulting transforms. Put
\(l=(L^{-1}+|b'|)^{-1},\ V=\sum_Xm_X/\lambda_X^2,\ \lambda_0=X_0+|b'|\) and \(r=(\log\prod R_X)'(b')\).
On \(|t|\le\eta\lambda_0\) the linear term is \(itr\) and the remaining complex log cost is at most \(cVt^2/M\). The tilted smoothing factors contract by \(\exp(-c_1Vt^2)\), and the baseline uniform contributes \(O((1+l|t|)^{-1})\). Take \(c/M\le c_1/2\) so that the exponential of the log error is absorbed by half the Gaussian decay. Then
\[
 \int_{|t|\le\eta\lambda_0}|\Psi-\ee^{itr}\Phi|\,dt
 \ll \frac1M\int_\R\frac{Vt^2\ee^{-c_1Vt^2/2}}{1+l|t|}\,dt
 \ll \frac{1}{M(l+\sqrt V)} .
\]
The last bound uses the smaller of the two estimates obtained with denominators \(1\) and \(l|t|\).
Outside this range, compare each block locally for \(|t|\le\eta\lambda_X\), globally otherwise. Its bounded cost is \(O(E_X\min(1,t^2/\lambda_X^2))\). At most one removed grid zero lies within \(h_0/3\); the factor \(U_L(b'+it)/U_L(b')\) cancels its singular loss, including at equality by continuity. Reserve four \(X_0\)-uniforms for integrability. The remaining smoothing dominates the bounded costs for fixed sufficiently large \(M\), giving far integral \(O(\lambda_0\exp(-c_\eta m_{X_0}))\) for both transforms by \cite[\S5.1]{nine}. This error is \(o((l+\sqrt V)^{-1})\) uniformly even at unbounded tilt:
\[
 \lambda_0 l\le1+X_0L,\qquad
 \lambda_0\sqrt V\le\sqrt{\sum_Xm_X}\le\exp(O_{K,C_0,M}(J)),\qquad
 m_{X_0}\ge MJ^4 .
\]
Fix the absolute disk fraction \(\eta\) after \(A_0\). Choose \(M\) absolute to absorb the block costs and make the near inversion error smaller than half the lower bound at the baseline mean below. Then increase \(J_0(K,C_0)\) until the far error is smaller than a quarter of that bound.

The tilted baseline density is log-concave and has variance \(O(l^2+V)\). Its value at its mean is at least \(c/(l+\sqrt V)\) by the entropy bound and Jensen's inequality \cite[\S5.2]{nine}. Fourier inversion therefore gives a strictly positive tilted density for \(F\) at the translated mean \((\log F_0)'(b')+r\). This point depends continuously on \(b'\). The baseline mean tends to the corresponding endpoint of \([-S,S]\) at the two tilt extremes, and \(r\to0\) for each fixed list because its logarithmic derivative is a finite sum of reciprocal linear factors, each tending to zero. Only continuity and these two limits for that list enter the intermediate value argument. The intermediate value theorem gives positivity throughout the interior, and continuity gives nonnegativity at the edges. Normalize at zero, translate forward and convolve the colors. An empty list requires only a point mass.
\end{proof}

\section{Two cutoffs and survival of the selected pole}
Choose \(\theta<\sigma<B\). If there is a real exponent above \(\sigma\), select the largest such exponent; otherwise select an upper exponent above \(\sigma\) of least positive ordinate, breaking ties by largest real part. Write \(\rho_*=\beta_*+i\omega\), \(\omega\ge0\). Normalize by \(\ee^{-\beta_*u}\). Call the nonreal pairs above \(\sigma\) other than the selected pair unwanted. For a large unwanted upper exponent \(\beta+i\gamma\), the targets are
\[
 (\beta-\beta_*)+i(\gamma+k\omega),\qquad k=0,\pm1 ,
\]
and their conjugates. The strip bound is \(K=B-\sigma\). For \(X=2^j\ge\omega\), every preimage of an augmented upper octave has ordinate at most \(2X+\omega\le3X\). Each original upper node contributes at most three times, so the occupancy is at most \(3N(3X)\ll_g X/\sqrt{j\log j}\) for large \(j\). Use \(T=U+|\omega|\) for Lemma~\ref{high}. Partition the original upper ordinates through \(U\) into three groups. With its \(J,X_0\), define
\[
 T_1=2X_0+3|\omega|+2,\quad J_1=\lceil\log_2(2+T_1)\rceil,\quad
 X_1=2^{\lceil10\log_2 J_1\rceil},\quad c_i=2X_i+2|\omega|\ (i=0,1).
\]
Eventually \(c_1<c_0<U\), since \(J_1\asymp\log J\).
\begin{itemize}
\item For \(c_0\le\gamma\le U\), all shifted ordinates are in \([X_0,T]\). Lemma~\ref{high} costs \(O_g(L)\).
\item For \(c_1\le\gamma<c_0\), all shifted ordinates are in \([X_1,T_1]\). Apply the \emph{published} finite filter \cite[Thm.~2]{nine} with height ceiling \(T_1\) and its weaker occupancy \(O_g(X/\sqrt j)\). Its span is \(O_g(\sqrt{\log J_1})=O_g(L)\). Both cutoffs are computed from the chosen ceilings even if an octave is empty.
\item For \(0<\gamma<c_1\), exact two-point factors cost at most \(\sum\pi/\gamma=O_g(1+\sqrt{\log J_1})\): finitely many small ordinates contribute a constant, and summing \(O_g(j^{-1/2})\) up to \(\log_2 c_1=O(\log J_1)\) gives the bound.
\end{itemize}
Translate the first two probabilities forward and convolve them \emph{before} selecting the phase. The transform of the convolution vanishes on the union of shifted triples. Selecting a phase for the first filter alone would leave its selected multiplier exposed to the uncontrolled multiplier of the second. For \(\omega>0\), multiply this probability by \(1+\cos(\omega v-\phi)\). Each unshifted unwanted zero persists by the two shifted zeros. If \(P_\mu(t)\) is its original Fourier transform, the unnormalized selected multiplier becomes
\(P_\mu(\omega)+\ee^{-i\phi}P_\mu(2\omega)/2+\ee^{i\phi}/2\).
Averaging its squared modulus over the four quarter turns gives at least \(1/4\). For a maximizing phase the numerator has modulus at least \(1/2\). Its modulus is bounded by the reweighted mass, since the weight is nonnegative and \(|\ee^{i\omega v}|=1\). The mass is therefore positive and at most two. Normalization leaves modulus at least \(1/4\). For real selection \(\omega=0\), the three shifted targets coincide. Their multiplicities fit the same \(3N(3X)\) count. No phase reweighting is needed.

For each low pair, now convolve a probability with masses proportional to \(1,\exp[-(\beta-\beta_*)\pi/\gamma]\) at \(0,\pi/\gamma\). For \(w>0\) and \(0\le\alpha\le\pi\), projecting \(1+w\ee^{i\alpha}\) onto direction \(\alpha/2\) gives modulus at least \((1+w)\cos(\alpha/2)\). At the selected mode take \(\alpha=\pi\omega/\gamma\). The large-\(\gamma\) factors retain the positive lower product of \(\cos(\pi\omega/(2\gamma))\) for \(\gamma\ge2\omega>0\), since the negative log of each cosine is \(O_\omega(\gamma^{-2})\) and the dyadic tail sum is bounded by \(\sum_{j\gg1} N(2^{j+1})2^{-2j}<\infty\). The remaining factors are finite in number. For a nonreal selection minimality gives \(\gamma\ge\omega\), and exact cancellation there requires a duplicate selected exponent. Thus every partial product retains a fixed positive modulus. Real selection retains mass one.

To suppress the tail \(\gamma>U\), append \(\lceil(B-\beta_*+1)U/\log2\rceil\) uniform factors on \([0,8/U]\). At the unwanted normalized exponent the modulus of each tail multiplier is at most \((1+\exp(8(B-\beta_*)/U))/8<1/2\) eventually. At the selected mode a single uniform has modulus \(1-O_\omega(U^{-2})\) by the sinc expansion. Over \(O_g(U)\) factors the product is \(1-O_g(U^{-1})\). The combined span remains \(W=O_g(L)\), and its probability density is bounded by \(U/8\). At origin \(t=U+O_g(1)\) absolute summability bounds the tail by a constant times \(\exp[(B-\beta_*)(t+W)-(B-\beta_*+1)U]\), hence it contributes \(O_g(\exp[-U+O_g(W+1)])\) after normalization. Terms at real parts at most \(\sigma\) and the remainder decay uniformly, using absolute summability and forward support. For complex selection advance the origin by at most one period to align the cosine. For real selection all retained real terms above \(\sigma\) are positive. Termwise integration is valid on each compact interval. The resulting average of \(\ee^{-\beta_*u}\max(g(u),0)\) exceeds a fixed \(c>0\), and the translated probability is supported on \([t,t+W]\). Since \(L/q(U)\to1\) and \(t-U\) is bounded, \(t-U+W\le Cq(U)\) eventually. The density bound now gives
\[
 c\le \frac U8\int_t^{t+W}\ee^{-\beta_*u}\max(g(u),0)\,du\le\frac U8\ee^{-(\beta_*-\theta)U} I_\theta(U,Cq(U)).
\]
Any fixed \(0<d<\beta_*-\theta\) gives the asserted exponential lower bound eventually. If \(H/q\to\infty\), monotonicity in length gives sufficiency. Otherwise choose a bounded-ratio subsequence and then a fixed \(D\) above its ratios. Section 2 supplies the single expansion witnessing necessity.

\section{Fixed windows above the endpoint}
Keep the same selection, now with \(b>1/2\). Choose a large integer \(m_0\). Treat original ordinates below \(2^{m_0}+2|\omega|\) as low; all shifts of the others have height at least \(2^{m_0}\). Partition the shifted upper list by octave indices \(m\le j<m^2\), iterating \(m\mapsto m^2\) from \(m_0\). For each group choose a dyadic \(A_m\asymp(\log m)^b\) and divide the entire complex target by \(A_m\).
The new octave \(k=j-\log_2 A_m\asymp j\) has occupancy
\[
 O_g\left(\frac{2^k A_m}{\sqrt j(\log j)^b}\right)=O_g(2^k/\sqrt k).
\]
The strip bound is uniform. At ceiling \(T'=2^{m^2}/A_m\) the new logarithmic height is comparable to \(m^2\); the rescaled minimum \(2^m/A_m\) eventually exceeds its dyadic tenth-power cutoff. Thus \cite[Thm.~2]{nine} applies with constants independent of the group. Push its probability forward by \(v\mapsto v/A_m\) to restore the original zeros. Each translated group costs \(O_g((\log m)^{1/2-b})\) in span. Since \(\log m\) doubles between groups, put \(\delta=b-1/2>0\). The sum of the span bounds, up to their common constant, is
\[
 \sum_{k\ge0}(2^k\log m_0)^{-\delta}
 =\frac{(\log m_0)^{-\delta}}{1-2^{-\delta}}.
\]

Partial convolutions are probabilities on a common compact forward interval. Pass to a weakly convergent subsequence. For each target \(s\), the continuous test function \(\ee^{sv}\) on that compact interval has integral zero from its group onward, so the limiting transform vanishes there. Choose the phase after taking this limit, and perform the single reweighting of Section 4 on the limiting probability, then convolve the finitely many low factors. Finally convolve a fixed uniform interval short enough to keep the selected multiplier nonzero. This gives a bounded density of fixed span killing the entire unwanted upper spectrum. Termwise integration at each origin follows from absolute summability on compact intervals. The same phase translation and decay estimates now give the asserted positive-part lower bound on a fixed forward window for each fixed rate \(0<d<\beta_*-\theta\). This proves sufficiency in Theorem~\ref{fixed}.

If \(H\) does not tend to infinity, take a diverging sequence of starts with \(H(U)\le M_H\). Choose \(\omega>0\) with \(\omega M_H<\pi/2\). On a subsequence \(\omega U\) converges modulo \(2\pi\). A fixed phase \(\phi\) places the limiting arc of length \(\omega M_H\) strictly inside the negative half of the cosine. Thus \(g(u)=\ee^{Bu}\cos(\omega u+\phi)\) is strictly negative throughout those windows eventually. Its single conjugate pair satisfies every stated count bound. This proves necessity.

\section*{Scope, further extensions, and assurance}
The classification concerns the eventual global count for the exponential-expansion class in Section 1. It covers the endpoint \(b=1/2\) and all real \(b>1/2\). The negative example uses the same expansion for the count and the closed-window obstruction. The conclusions rely on absolute coefficient summability and the stated time-domain remainder bound.

\paragraph{Research standard, status and verification.}
Both theorems have candidate status under the author's AI Assisted Mathematical Research Public Release Standard (AIM-R v2.6, editorial edition 2 \cite{aimr}). \textbf{All proved results in this paper are formalized and verified in Lean.} This includes both directions of both classifications and the shorter high filter. Codex checked the Version 1 statements against the private Revision 2 formal target, rebuilt the proof development from source in Lean 4.19.0, and audited its transitive axioms. The principal exports use only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The fixed-window formal proof uses an equivalent real-scale grouping and obtains the limit by Banach--Alaoglu and Riesz representation.

Claude provided adversarial review of both proofs in the final publication cycle. GPT also reviewed the proofs in fresh OpenAI sessions. OpenAI's Codex prepared the arguments and manuscript and rebuilt the Lean development from source into an empty output directory. GPT developed the formal proofs. Claude suggested the original Landau investigation. The exposition follows \cite{read}. The support archive \texttt{triple-log-windows-v1-support.zip} includes the editable sources, pinned Lean replay and the Verification and Reproducibility Report at \texttt{verification/report.pdf}. The author directs the research and takes responsibility for corrections. Original material is released under CC0 1.0, subject to third-party rights. For comments and corrections, use \url{https://tally.so/r/XxVr7O} and identify the version and statement or page.

\end{document}